\documentclass[11pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Transcendence and one-sided rational approximation on the Lopez-Stoll staircases},
  pdfauthor={Elias De Jesus},
  pdfsubject={Hecke-Mahler series; one-sided irrationality exponents},
  pdfkeywords={Hecke-Mahler series, devil's staircase, irrationality exponent,
               one-sided approximation, Sturmian word, 3x+1 conjugacy map}}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{question}[theorem]{Question}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\N}{\mathbb{N}}

\newcommand{\lb}{\log_2 3}
\newcommand{\code}[1]{\texttt{#1}}

\title{Transcendence and one-sided rational approximation\\ on the L\'opez--Stoll staircases}
\author{Elias De Jes\'us\\[2pt]
\small ORCID \href{https://orcid.org/0009-0007-0190-9143}{0009-0007-0190-9143}}
\date{12 December 2026}

\begin{document}
\maketitle

\begin{abstract}
In 2009 L\'opez and Stoll attached to the $3x+1$ conjugacy map two real devil's
staircases, $F$ on $(\log_3 2,1]$ and $F^{*}$ on $(0,\log_3 2)$, and wrote of the first:
``It seems that $F$ additionally maps irrationals to transcendental numbers. We have no
proof.'' We answer that remark by identifying both staircases with Hecke--Mahler series:
$F(x)=-1-\tfrac16 H_{1/x-1}(\tfrac23,2)$ and $F^{*}(x)=\tfrac16 H_{x}(\tfrac12,3)$, where
$H_u(z,w)=\sum_{n\ge1}z^{n}\sum_{1\le j\le\lfloor nu\rfloor}w^{j}$. In each case the
convergence condition is exactly the stated interval, and transcendence at every
irrational point then follows from Loxton and van der Poorten's 1977 theorem. We then
study how well rationals approximate a staircase value \emph{from each side}
separately. For $x=[0;4,4,5,4,6,4,7,4,\dots]$ and $y=F^{*}(x)$ we obtain
$\mu_-(y)=\infty$ and $\mu_+(y)=5D=3.1303303514\dots$, with $D=1-x\lb$: a real number
that is Liouville from below and has a finite, explicitly computed exponent from above.
More generally, for every irrational $x=[0;a_1,a_2,\dots]$ with all $a_n\ge4$ the two
one-sided exponents are $D$ times $1$ plus the limit superior of $q_{n+1}/q_n$ over the
even, respectively odd, indices. The proof is elementary given L\'opez--Stoll's
endpoint identities: the corrected endpoints have exactly computed reduced denominators,
their signs alternate with the index, and every other reduced fraction $A/B$ satisfies
$|y-A/B|>2^{-13}B^{-3}$. All numerical statements are reproduced by the exact-arithmetic
scripts accompanying this note.
\end{abstract}

\noindent\textbf{Source, PDF and verification scripts:}
\begin{center}\small
\href{https://github.com/innerlightr-wq/collatz-two-block-occupation/tree/main/notes/lopez-stoll-staircases}{\texttt{github.com/innerlightr-wq/collatz-two-block-occupation}}\\
\href{https://github.com/innerlightr-wq/collatz-two-block-occupation/tree/main/notes/lopez-stoll-staircases}{\texttt{/tree/main/notes/lopez-stoll-staircases}}
\end{center}


\section{Introduction}\label{sec:intro}

Let $T$ be the $3x+1$ map on the $2$-adic integers and let $\Phi$ be the
Bernstein--Lagarias conjugacy, which sends a parity vector to the $2$-adic integer it
codes \cite{Bernstein94,BernsteinLagarias96}. L\'opez and Stoll \cite{LS09} computed
$\Phi$ on mechanical (Sturmian) words of intercept $0$ and, in their \S4, studied the
associated \emph{real-valued} function. Throughout we write
\[
  c:=\log_3 2=0.6309297535714574\ldots,\qquad \lb=1/c=1.5849625007\ldots
\]
Their Definition~26 gives a function $F$ on $(c,1]$, their Definition~28 a companion
$F^{*}$ on $(0,c)$; both are strictly increasing devil's staircases, rational at
rationals and irrational at irrationals. On page~158 of \cite{LS09} they write, of $F$:

\begin{quote}
``The function is similar to other devil's staircases. Perhaps the first one of this type
was given by B\H ohmer \cite{Bohmer27}, proving the transcendence of certain dyadic
fractions. \emph{It seems that $F$ additionally maps irrationals to transcendental
numbers. We have no proof.}''
\end{quote}

\noindent
The question was not revisited in their later preprint \cite{LS21}, which mentions $F$
and $F^{*}$ only for irrationality.

This note does two things.

\textbf{First} (\S\ref{sec:identities}), it answers the remark by writing both staircases
as Hecke--Mahler series. With
\begin{equation}\label{eq:H}
  H_u(z,w):=\sum_{n\ge1}z^{n}\sum_{1\le j\le\lfloor nu\rfloor}w^{j}
\end{equation}
we prove
\[
  F(x)=-1-\tfrac16\,H_{1/x-1}\!\left(\tfrac23,2\right)\ \ (x\in(c,1)\setminus\Q),
  \qquad
  F^{*}(x)=\tfrac16\,H_{x}\!\left(\tfrac12,3\right)\ \ (x\in(0,c)\setminus\Q).
\]
In both cases the Hecke--Mahler convergence condition $|zw^{u}|<1$ reduces to exactly the
stated interval, with no slack at either end, and transcendence at every irrational
argument is then a specialisation of Loxton and van der Poorten \cite[Theorem~8]{LvdP77}.
We claim no novelty for the transcendence input itself; what is supplied here is the
substitution. Section~\ref{sec:credit} says precisely what each source gives.

\textbf{Second} (\S\ref{sec:onesided}), it asks a finer question that the transcendence
statement does not touch: given one staircase value, how well can rationals approach it
\emph{from below}, and how well \emph{from above}? These two exponents can differ, and
one of them can be infinite while the other is finite. The headline case is
Example~\ref{ex:main}; the general statement is Theorem~\ref{thm:parity}.
For the same rational endpoints, Appendix~\ref{app:twoplaces} gives an exact product
identity for consecutive endpoints and an asymptotic product formula for the errors at
the real and $3$-adic limits.

A word on scope. Sections \ref{sec:intro}--\ref{sec:question} concern \emph{real}
numbers attached to mechanical words; Appendix~\ref{app:twoplaces} adds one $3$-adic
number, $y_3\in\Z_3$, and nothing further. The $2$-adic values $\Phi(v)$ are different
numbers again, in a different completion of $\Q$, and no statement below bears on them or
on the Collatz conjecture; see Remark~\ref{rem:2adic}.

\section{The two staircases as Hecke--Mahler series}\label{sec:identities}

\subsection{L\'opez--Stoll's setting}

Fix $0<x\le 1$. The \emph{upper mechanical word} of slope $x$ and intercept $0$ is
$m_x=(\lceil (j+1)x\rceil-\lceil jx\rceil)_{j\ge0}$, an element of $\{0,1\}^{\N}$
\cite[Definition~10]{LS09}. Let $d_0<d_1<\cdots$ be the positions of its letters $1$.

\begin{lemma}[{\cite[Lemma~11]{LS09}}]\label{lem:L11}
$d_i=\lfloor i/x\rfloor$ for every $i\ge0$.
\end{lemma}

The conjugacy map is given on digits by
$\Phi\bigl(\sum_i 2^{d_i}\bigr)=-\sum_{i\ge0}2^{d_i}3^{-(i+1)}$
\cite[eq.~(2)]{LS09}. For a finite word $w$ let $\varphi$ be the Halbeisen--Hungerb\"uhler
function \cite{HH97}, $\varphi(\varepsilon)=0$, $\varphi(w0)=\varphi(w)$,
$\varphi(w1)=3\varphi(w)+2^{|w|}$; if $p/q$ is in lowest terms then $m_{p/q}$ is purely
periodic with period the Christoffel word of length $q$ and height $p$, and
\begin{equation}\label{eq:L14}
  \Phi(m_{p/q})=\frac{\varphi(m_{p/q})}{2^{q}-3^{p}}
\end{equation}
\cite[Lemmas~12 and 14]{LS09}. Write $p_n/q_n$ for the convergents of an irrational $x$,
indexed from $p_0/q_0=0/1$ and $p_1/q_1=1/a_1$, and set
\begin{equation}\label{eq:H_n}
  H_n:=2^{q_n}-3^{p_n},\qquad g(p/q):=\frac{2^{q}}{6(3^{p}-2^{q})},\qquad
  g'(p/q):=g(p/q)+\tfrac16=\frac{3^{p-1}}{2(3^{p}-2^{q})} .
\end{equation}
Definition~26 of \cite{LS09} sets $F(p/q):=\Phi(m_{p/q})$ and, for irrational $x\in(c,1]$,
$F(x):=-\lim_k P_k/Q_k$, the limit of the generalised continued fraction of their
Theorem~1; Lemmas~24 and 25 of \cite{LS09} give $g(p_k/q_k)\to0$ and the convergence.
Definition~28 does the same on $(0,c)$ with the dual expansion of their eqs.~(15)--(22),
whose endpoints we meet in \S\ref{sec:onesided}.

\subsection{The series form at an irrational slope}

\begin{lemma}\label{lem:seriesF}
For irrational $x\in(c,1)$,
$\displaystyle F(x)=-\sum_{i\ge0}\frac{2^{\lfloor i/x\rfloor}}{3^{\,i+1}}$,
an absolutely convergent series.
\end{lemma}

\begin{proof}
If $p/q\in(c,1)$ then $2^{q/p}<3$, so $\sum_{i\ge0}2^{\lfloor iq/p\rfloor}3^{-(i+1)}$
converges in $\R$; splitting $i=r+np$ with $0\le r<p$ and summing the geometric series in
$n$ gives, exactly as in the $2$-adic computation of \cite[Lemma~12]{LS09},
\[
  -\sum_{i\ge0}\frac{2^{\lfloor iq/p\rfloor}}{3^{\,i+1}}
   =\frac{3^{p}}{2^{q}-3^{p}}\sum_{r=0}^{p-1}\frac{2^{\lfloor rq/p\rfloor}}{3^{\,1+r}}
   =\frac{\varphi(m_{p/q})}{2^{q}-3^{p}}=F(p/q),
\]
the middle equality being \eqref{eq:L14} together with
$\varphi(w)=\sum_{i=0}^{h-1}3^{\,h-1-i}2^{d_i}$ \cite[eq.~(7)]{LS09} and
Lemma~\ref{lem:L11}. By \cite[Theorem~1, Lemmas~24--25 and Definition~26]{LS09},
$F(x)=\lim_k F(p_k/q_k)$. Fix $a$ with $1/x<a<\lb$. For all large $k$ we have
$q_k/p_k<a$, so every term is dominated by $2^{ia}3^{-(i+1)}$, which is summable; and for
each fixed $i\ge1$ the number $i/x$ is irrational, so
$\lfloor iq_k/p_k\rfloor\to\lfloor i/x\rfloor$. Dominated convergence finishes the proof.
\end{proof}

The companion runs through the dual expansion. On $(0,c)$ the series of
Lemma~\ref{lem:seriesF} \emph{diverges}, which is why \cite[\S4]{LS09} abandons the
na\"\i ve extension of $F$ there and builds $F^{*}$ instead; see
Remark~\ref{rem:notextension}.

\begin{lemma}\label{lem:seriesFs}
For irrational $x\in(0,c)$,
$\displaystyle F^{*}(x)=\sum_{j\ge1}\frac{3^{\,j-1}}{2^{\lceil j/x\rceil}}$,
an absolutely convergent series.
\end{lemma}

\begin{proof}
For $p/q\in(0,c)$ in lowest terms, $3^{p}<2^{q}$. The positions of the $p$ letters $1$ in
the period of $m_{p/q}$ are $\lfloor iq/p\rfloor$, $0\le i<p$, so by
\cite[eq.~(7)]{LS09} the finite carry is
$\varphi(m_{p/q})=\sum_{i=0}^{p-1}3^{\,p-1-i}2^{\lfloor iq/p\rfloor}$. Divide by $2^{q}$
and substitute $j=p-i$; since $\lfloor (p-j)q/p\rfloor=q-\lceil jq/p\rceil$ one gets
\begin{equation}\label{eq:Fsrat}
  F^{*}(p/q)=\frac{\varphi(m_{p/q})}{2^{q}-3^{p}}
  =\frac{\sum_{j=1}^{p}3^{\,j-1}2^{-\lceil jq/p\rceil}}{1-3^{p}/2^{q}} .
\end{equation}
By \cite[(15),(16) and Definition~28]{LS09}, $F^{*}(x)=\lim_k F^{*}(p_k/q_k)$: the
entries of their (16) of even index are the uncorrected values $F^{*}(p_k/q_k)$, those of
odd index carry the correction $g'(p_k/q_k)$ of \eqref{eq:H_n}, which tends to $0$.
Choose $a$ with $\lb<a<1/x$. Eventually $q_k/p_k>a$, so the $j$th numerator term is at
most $\tfrac13(3\cdot2^{-a})^{j}$ with $3\cdot2^{-a}<1$, a summable majorant, while
$3^{p_k}/2^{q_k}\to0$. For each fixed $j$, $j/x\notin\Z$, so
$\lceil jq_k/p_k\rceil\to\lceil j/x\rceil$. Dominated convergence again.
\end{proof}

\subsection{The identities}

\begin{theorem}\label{thm:A}
For every irrational $x\in(c,1)$, with $u=1/x-1\in(0,\lb-1)$,
\[
  F(x)\;=\;-1-\tfrac16\,H_{u}\!\left(\tfrac23,2\right)
        \;=\;-\tfrac13\Bigl(1+\sum_{n\ge1}\bigl(\tfrac23\bigr)^{n}2^{\lfloor nu\rfloor}\Bigr).
\]
\end{theorem}

\begin{proof}
Since $1<1/x<\lb$ we have $0<u<\lb-1=0.5849\ldots<1$ and $u$ is irrational. Also
$\lfloor i/x\rfloor=i+\lfloor iu\rfloor$, and $2^{m}=1+\tfrac12\sum_{j=1}^{m}2^{j}$ for
every integer $m\ge0$. Hence, by Lemma~\ref{lem:seriesF},
\[
  F(x)=-\tfrac13\sum_{i\ge0}\Bigl(\tfrac23\Bigr)^{i}2^{\lfloor iu\rfloor}
      =-\tfrac13\Bigl[\sum_{i\ge0}\Bigl(\tfrac23\Bigr)^{i}
        +\tfrac12\sum_{i\ge1}\Bigl(\tfrac23\Bigr)^{i}\sum_{j=1}^{\lfloor iu\rfloor}2^{j}\Bigr]
      =-\tfrac13\Bigl[3+\tfrac12H_u\bigl(\tfrac23,2\bigr)\Bigr],
\]
the term $i=0$ having an empty inner sum. The second form follows from the first line.
\end{proof}

\begin{theorem}\label{thm:B}
For every irrational $x\in(0,c)$,
\[
  F^{*}(x)=\tfrac16\,H_{x}\!\left(\tfrac12,3\right)
          =\tfrac14\Bigl(\sum_{n\ge1}2^{-n}3^{\lfloor nx\rfloor}-1\Bigr).
\]
\end{theorem}

\begin{proof}
For irrational $x$ and integers $j,n\ge1$ one has $j\le\lfloor nx\rfloor$ if and only if
$n\ge\lceil j/x\rceil$. Summing the lattice $\{(n,j):1\le j\le\lfloor nx\rfloor\}$ in the
other order,
\[
  H_x\bigl(\tfrac12,3\bigr)=\sum_{j\ge1}3^{j}\sum_{n\ge\lceil j/x\rceil}2^{-n}
   =\sum_{j\ge1}3^{j}2^{\,1-\lceil j/x\rceil}=6\sum_{j\ge1}3^{\,j-1}2^{-\lceil j/x\rceil},
\]
which is $6F^{*}(x)$ by Lemma~\ref{lem:seriesFs}. The second form follows from
$\sum_{j=1}^{m}w^{j}=(w^{m+1}-w)/(w-1)$ with $w=3$.
\end{proof}

\subsection{Transcendence}

The series \eqref{eq:H} is the Hecke--Mahler series in the normalisation of Bugeaud and
Laurent \cite[\S1]{BL23}, who write $F_{\theta,\rho}(z_1,z_2)$ for
$\sum_{k_1\ge1}\sum_{k_2=1}^{\lfloor k_1\theta+\rho\rfloor}z_1^{k_1}z_2^{k_2}$; thus
$H_u(z,w)=F_{u,0}(z,w)$. Mahler \cite{Mahler29} introduced it and settled $\rho=0$ for
quadratic $\theta$; Loxton and van der Poorten \cite[Theorem~8]{LvdP77} settled $\rho=0$
for every irrational $\theta\in(0,1)$: $F_{\theta,0}(\beta,\alpha)$ is transcendental for
all nonzero algebraic $\alpha,\beta$ with $|\beta\alpha^{\theta}|<1$ and
$\beta^{q_k}\alpha^{p_k}\neq1$ for all $k\ge1$, where $p_k/q_k$ are the convergents of
$\theta$. Bugeaud and Laurent \cite[Theorem~1.1]{BL23} removed the exceptional condition
and allowed arbitrary intercepts.

\begin{corollary}\label{cor:transc}
$F(x)$ is transcendental for every irrational $x\in(c,1)$, and $F^{*}(x)$ is
transcendental for every irrational $x\in(0,c)$. On each interval the staircase takes an
algebraic value exactly at the rational points, where its value is rational.
\end{corollary}

\begin{proof}
Right-hand side: take $\theta=u=1/x-1$, $(\beta,\alpha)=(2/3,2)$. Then
$|\beta\alpha^{\theta}|=\tfrac23\cdot2^{1/x-1}=2^{1/x}/3<1$ if and only if $1/x<\lb$, that
is, if and only if $x>c$; so the convergence condition is exactly the domain. Moreover
$\beta^{q}\alpha^{p}=2^{p+q}/3^{q}\neq1$ for $q\ge1$, since $3^{q}$ is odd and $>1$.
Left-hand side: take $\theta=x$, $(\beta,\alpha)=(1/2,3)$; then
$|\beta\alpha^{\theta}|=3^{x}/2<1$ exactly when $x<c$, and
$\beta^{q}\alpha^{p}=3^{p}/2^{q}\neq1$ for $q\ge1$. In each case
\cite[Theorem~8]{LvdP77} applies, and Theorems~\ref{thm:A} and \ref{thm:B} transport the
conclusion through a map $t\mapsto\lambda t+\nu$ with $\lambda\in\Q^{\times}$,
$\nu\in\Q$. At a rational slope the value is a ratio of integers with nonzero denominator
by \eqref{eq:L14} and \eqref{eq:Fsrat}. The critical slope $x=c$ lies in neither domain.
\end{proof}

\begin{remark}\label{rem:quadratic}
When $u$ (resp.\ $x$) is a quadratic irrational the chain of functional equations closes
and the conclusion is already Mahler's \cite{Mahler29}; this covers, for instance,
$x=\sqrt2/2$ on the right, where $u=\sqrt2-1=[0;\overline{2}]$.
\end{remark}

\begin{remark}\label{rem:notextension}
$F^{*}$ is \emph{not} the artificial extension of $F$ discussed on p.~159 of \cite{LS09}.
There, for $0<\alpha<c$, the real sequence $(-P_k/Q_k)$ of their Theorem~1 has two limit
points and one may define a function by its upper limit; that function is positive, has
gaps to the left of every rational, and is explicitly abandoned (``So we abandon $F$ and
construct a new function $F^{*}$''). On $(0,c)$ the number $\varphi(m_{p/q})/(2^{q}-3^{p})$
used by Definition~28 is no longer $\Phi_{\R}(m_{p/q})$, because the real series diverges
there.
\end{remark}

\begin{remark}\label{rem:2adic}
Corollary~\ref{cor:transc} concerns real numbers. The $2$-adic values $\Phi(v)\in\Z_2$
of the same words are different objects; their transcendence over $\Q$ is a separate
question, settled for Sturmian words by other means \cite{Allikvere26,DJ26hex}. The real
series converges precisely when the density of letters $1$ exceeds $c$, so the two
settings do not even have the same domain. Neither implies the other.
\end{remark}

\section{One-sided rational approximation}\label{sec:onesided}

\subsection{The exponents}

\begin{definition}\label{def:mu}
For irrational $y$ let $\mu_-(y)$ be the supremum of the real $s$ for which
$0<y-A/B<B^{-s}$ holds for infinitely many reduced fractions $A/B$ with $B>0$, and
$\mu_+(y)$ the supremum of those $s$ for which $0<A/B-y<B^{-s}$ holds infinitely often.
Thus $\mu(y)=\max(\mu_-(y),\mu_+(y))$ is the ordinary irrationality exponent, and
$\mu_{\pm}(y)\ge 2$ always. A positive rational multiple preserves both exponents; a
negative one interchanges them.
\end{definition}

Throughout this section $x=[0;a_1,a_2,\dots]$ is irrational with
\begin{equation}\label{eq:hyp}
  a_n\ge4\quad\text{for every }n\ge1,
\end{equation}
$p_n/q_n$ are its convergents indexed from $p_0/q_0=0/1$, $y:=F^{*}(x)$ and
\[
  D:=1-x\lb .
\]
Hypothesis \eqref{eq:hyp} forces $x<1/a_1\le1/4$, hence
\begin{equation}\label{eq:Dbig}
  D>1-\tfrac14\lb=0.6037593748\ldots>\tfrac35 ,
\end{equation}
and $q_{n+1}\ge4q_n$ for every $n\ge0$.

\subsection{The example}

\begin{example}\label{ex:main}
Let $x=[0;4,4,5,4,6,4,7,4,8,\dots]$, so $a_1=4$, $a_n=4$ for even $n$, and
$a_n=(n+7)/2$ for odd $n\ge3$. Then $x=0.2359260421241559\ldots$,
$D=0.6260660702896530\ldots$, and
\[
  \boxed{\ \mu_-\bigl(F^{*}(x)\bigr)=\infty,\qquad
          \mu_+\bigl(F^{*}(x)\bigr)=5D=3.1303303514\ldots\ }
\]
Indeed $q_{n+1}/q_n=a_{n+1}+q_{n-1}/q_n$. For $n$ even the index $n+1$ is odd, so
$a_{n+1}\in\{5,6,7,\dots\}$ and these ratios increase without bound; for $n$ odd we have
$a_{n+1}=4$ and $q_{n-1}/q_n\le1/a_n\to0$, so those ratios decrease to $4$. The measured
ratios are
\[
\begin{array}{llllllll}
 n \text{ even}: & 5.2353 & 6.2386 & 7.2404 & 8.2417 & 9.2426 & 10.2434 & 11.2440\\
 n \text{ odd} : & 4.1910 & 4.1603 & 4.1381 & 4.1213 & 4.1082 & 4.0976 &
\end{array}
\]
for $n=2,4,\dots,14$ and $n=3,5,\dots,13$. Theorem~\ref{thm:parity} then gives the two
displayed values. So $F^{*}(x)$ is a Liouville number --- hence $\mu(F^{*}(x))=\infty$ ---
yet it is approximable from above only to the finite exponent $3.1303303514\ldots$.
\end{example}

The example is stated first because it shows what has to be proved: a statement about
\emph{one} side cannot be read off any two-sided irrationality measure, since no finite
two-sided measure exists for this number at all.

\subsection{The corrected endpoints}

Everything rests on the dual expansion of \cite[(15)--(22)]{LS09}. Write
\begin{equation}\label{eq:rn}
  r_n:=\frac{P'_n}{V_n}:=
  \begin{cases}
    \dfrac{\varphi(m_{p_n/q_n})}{H_n}, & n\text{ even},\\[8pt]
    \dfrac{2\varphi(m_{p_n/q_n})-3^{\,p_n-1}}{2H_n}, & n\text{ odd},
  \end{cases}
  \qquad
  d_n:=\frac{3^{\,p_n+p_{n+1}-1}}{2H_nH_{n+1}} .
\end{equation}
The second line is $F^{*}(p_n/q_n)+g'(p_n/q_n)$ with $g'$ as in \eqref{eq:H_n}; the first
is the bare staircase value. By \eqref{eq:hyp}, $p_n/q_n\le1/4<c$, so $H_n>0$ and
$d_n>0$. L\'opez and Stoll prove
\begin{equation}\label{eq:LS2021}
  P'_{n+1}V_n-P'_nV_{n+1}=(-1)^{n}3^{\,p_{n+1}+p_n-1},
  \qquad
  \frac{P'_{n+1}}{V_{n+1}}=\sum_{j=0}^{n}(-1)^{j}d_j ,
\end{equation}
their (20) and (21), and $r_n\to y$, their (22) with Definition~28.

\begin{proposition}[reduced denominators]\label{prop:red}
For every $n\ge0$ the fraction $r_n$ in \eqref{eq:rn} is already in lowest terms: $V_n=H_n$
for $n$ even and $V_n=2H_n$ for $n$ odd, and $\gcd(P'_n,V_n)=1$.
\end{proposition}

\begin{proof}
By the determinant identity in \eqref{eq:LS2021}, $\gcd(P'_n,V_n)$ divides
$3^{\,p_{n+1}+p_n-1}$, so it is a power of $3$. For $n\ge1$ we have $p_n\ge1$, hence
$H_n=2^{q_n}-3^{p_n}\equiv2^{q_n}\not\equiv0\pmod 3$; and the extra factor $2$ at odd $n$
is a power of $2$. Therefore $3\nmid V_n$ and the gcd is $1$. (For $n=0$, $V_0=H_0=1$.)
The factor $2$ at odd $n$ survives for a second reason: $2\varphi(m_{p_n/q_n})-3^{\,p_n-1}$
is odd.
\end{proof}

\begin{lemma}[sizes]\label{lem:sizes}
For $n\ge1$, $\;q_n-\tfrac13\le\log_2 H_n\le q_n$; consequently
$|\log_2 V_n-q_n|\le1$ for every $n\ge0$; and for every $n\ge0$,
\begin{equation}\label{eq:dsize}
  \bigl|\log_2 d_n+D\,(q_n+q_{n+1})\bigr|<\tfrac72 .
\end{equation}
\end{lemma}

\begin{proof}
$3^{p_n}/2^{q_n}=2^{-(q_n-p_n\lb)}$ and $q_n-p_n\lb\ge q_n(1-\tfrac14\lb)\ge0.6\,q_n\ge2.4$
for $n\ge1$ by \eqref{eq:Dbig} and $q_n\ge4$; so $3^{p_n}/2^{q_n}\le2^{-2.4}<1/5$ and
$\log_2 H_n=q_n+\log_2(1-3^{p_n}2^{-q_n})\in[q_n-\tfrac13,q_n]$. Hence
$\log_2 V_n\in[q_n-\tfrac13,q_n]$ for $n$ even and $\log_2 V_n\in[q_n+\tfrac23,q_n+1]$ for
$n$ odd, so $|\log_2 V_n-q_n|\le1$; for $n=0$, $V_0=H_0=1$ and $\log_2V_0=0=q_0-1$.

For \eqref{eq:dsize}, write $\delta_m:=q_m-\log_2 H_m$, so that
$\delta_m\in[0,\tfrac13]$ for $m\ge1$ and $\delta_0=1$, and put
$E:=\bigl(p_n+p_{n+1}-x(q_n+q_{n+1})\bigr)\lb$. Taking $\log_2$ in the definition
\eqref{eq:rn} of $d_n$ --- and keeping the $-1$ in the exponent of $3$, which contributes
a term $-\lb$ --- gives the exact identity
\begin{equation}\label{eq:dexact}
  \log_2 d_n=(p_n+p_{n+1}-1)\lb-1-\log_2 H_n-\log_2 H_{n+1},
\end{equation}
and therefore, because $x\lb=1-D$,
\[
  \log_2 d_n+D\,(q_n+q_{n+1})=-1-\lb+\delta_n+\delta_{n+1}+E .
\]
Since $|p_m-xq_m|<1/q_{m+1}$ we have $|E|\le\lb\,(1/q_{n+1}+1/q_{n+2})$, which for every
$n\ge0$ is at most $\lb(\tfrac14+\tfrac1{17})<0.49<0.8$, by $q_1\ge4$ and $q_2\ge17$; and
$\delta_n+\delta_{n+1}\in[0,\tfrac43]$ for every $n\ge0$, the upper end coming from
$\delta_0=1$. Hence the right-hand side lies in
$[-1-\lb-0.8,\;-1-\lb+\tfrac43+0.8]\subset[-3.39,-0.45]$, so \eqref{eq:dsize} holds, for
$n=0$ as well as for $n\ge1$.

Separating the two cases sharpens this: for $n\ge1$ one has $q_{n+1}\ge17$ and
$q_{n+2}\ge72$, so $|E|\le\lb(\tfrac1{17}+\tfrac1{72})<0.12$ and
$\delta_n+\delta_{n+1}\in[0,\tfrac23]$, putting the quantity in $[-2.71,-1.79]$; for
$n=0$ it is $E-\lb+\delta_1\in[-2.08,-0.76]$. In both cases its modulus is below
$\tfrac{11}{4}$. We state \eqref{eq:dsize} with $\tfrac72$ because that is the constant
carried through Proposition~\ref{prop:cubic}.
\end{proof}

\begin{lemma}[the ratio identity]\label{lem:ratio}
Put $T_n:=2^{q_n}/3^{p_n}$, so that $H_n=3^{p_n}(T_n-1)$. Then
\begin{equation}\label{eq:dT}
  d_n=\frac{1}{6\,(T_n-1)(T_{n+1}-1)},
  \qquad
  \frac{d_{n+1}}{d_n}=\frac{T_n-1}{T_{n+2}-1},
  \qquad
  T_{n+2}=T_n\,T_{n+1}^{\,a_{n+2}} .
\end{equation}
In particular $0<d_{n+1}<d_n$ if and only if $T_n>1$ and $T_{n+1}>1$, that is, if and only
if $p_n/q_n<c$ and $p_{n+1}/q_{n+1}<c$.
\end{lemma}

\begin{proof}
From \eqref{eq:rn},
$d_n=3^{\,p_n+p_{n+1}-1}/\bigl(2\cdot3^{p_n}(T_n-1)\cdot3^{p_{n+1}}(T_{n+1}-1)\bigr)$, and the
powers of $3$ cancel to leave $3^{-1}/\bigl(2(T_n-1)(T_{n+1}-1)\bigr)$, which is the first
identity. Dividing the identity at $n+1$ by the one at $n$ gives the second. The third is
$q_{n+2}=a_{n+2}q_{n+1}+q_n$ and $p_{n+2}=a_{n+2}p_{n+1}+p_n$ read in the exponents. For the
last sentence, $T_m>1\iff2^{q_m}>3^{p_m}\iff p_m/q_m<\log_3 2=c$; if $T_n,T_{n+1}>1$ then
$d_n>0$ and $T_{n+2}=T_nT_{n+1}^{a_{n+2}}>T_n$ because $a_{n+2}\ge1$, so
$d_{n+1}/d_n<1$; and conversely $d_n>0$ forces $T_n,T_{n+1}$ to be on the same side of $1$,
while $d_{n+1}>0$ forces $T_{n+1},T_{n+2}$ to be, so all three exceed $1$ as soon as one does
and $a_{n+2}\ge1$.
\end{proof}

\begin{proposition}[the sides, at every slope]\label{prop:signgen}
Let $x\in(0,c)$ be \emph{any} irrational, with convergents $p_n/q_n$, and let $n_0=n_0(x)$
be the least index with $p_m/q_m<c$ for every $m\ge n_0$; it is finite because
$p_m/q_m\to x<c$. Then for every $n\ge n_0$,
\[
  d_n>d_{n+1}>0,\qquad (-1)^n\bigl(y-r_n\bigr)>0,\qquad
  d_n-d_{n+1}\le|y-r_n|\le d_n .
\]
Every sufficiently late endpoint of even index therefore lies strictly below $F^{*}(x)$,
and every sufficiently late one of odd index strictly above it. No hypothesis on the
partial quotients of $x$ is used.
\end{proposition}

\begin{proof}
For $n\ge n_0$ all of $T_n,T_{n+1},T_{n+2}$ exceed $1$, so Lemma~\ref{lem:ratio} gives
$0<d_{n+1}<d_n$. By \eqref{eq:LS2021}, $y-r_n=\sum_{j\ge n}(-1)^{j}d_j$ is then an
alternating series with strictly decreasing positive terms tending to $0$, so its sign is
that of its first term, $(-1)^{n}$, and its modulus lies between $d_n-d_{n+1}$ and $d_n$.
\end{proof}

\begin{remark}\label{rem:where4}
Proposition~\ref{prop:signgen} is the strongest directional statement the endpoint identity
supports, and it is uniform in the slope: the parity of the index decides the side at every
irrational $x\in(0,c)$, with only the threshold $n_0(x)$ depending on $x$. The hypothesis
$a_n\ge4$ of \eqref{eq:hyp} is \emph{not} used here. It is used twice, and only twice, in
what follows: to get $D>3/5$, which is what makes the cubic separation of
Proposition~\ref{prop:cubic} work, and to get $5D>3$, which is what makes the endpoints beat
that separation. Both are needed for the \emph{exact exponents} of
Theorem~\ref{thm:parity}, neither for the sides. A separate point of bookkeeping: the parity
convention is the one fixed by \cite[(16)]{LS09} --- even index the bare value
$F^{*}(p_n/q_n)$, odd index the value corrected by $g'$ --- and the sign law is stated for
that convention.
\end{remark}

\begin{proposition}[signs and enclosure]\label{prop:sign}
Under \eqref{eq:hyp} one has $n_0(x)=0$, so $d_{n+1}<d_n$ for every $n\ge0$ ---
indeed $d_{n+1}/d_n\le2^{-2.6}$ --- and consequently
\[
  (-1)^{n}\bigl(y-r_n\bigr)>0
  \qquad\text{and}\qquad
  d_n-d_{n+1}\;\le\;|y-r_n|\;\le\;d_n .
\]
That is: the endpoints of \emph{even} index lie strictly below $y$, those of \emph{odd}
index strictly above, and no endpoint serves both sides.
\end{proposition}

\begin{proof}
Under \eqref{eq:hyp} every convergent satisfies $p_n/q_n\le1/a_1\le1/4<c$, so $n_0(x)=0$
and Proposition~\ref{prop:signgen} applies from the start. For the quantitative rate used
later, \eqref{eq:dsize} gives $\log_2(d_{n+1}/d_n)\le-D(q_{n+2}-q_n)+7$, while
\eqref{eq:hyp} gives $q_{n+2}=a_{n+2}q_{n+1}+q_n\ge4(4q_n+q_{n-1})+q_n\ge17q_n$, so
$q_{n+2}-q_n\ge16q_n\ge16$ and by \eqref{eq:Dbig} the right side is at most
$-0.6\cdot16+7=-2.6<0$; thus $d_{n+1}/d_n\le2^{-2.6}$ for every $n\ge0$.
\end{proof}

\begin{proposition}[the exponent at an endpoint]\label{prop:en}
For $n\ge1$ one has $V_n>1$; put
\[
  e_n:=\frac{-\log|y-r_n|}{\log V_n}\qquad(n\ge1).
\]
Then $e_n=D\bigl(1+q_{n+1}/q_n\bigr)+\varepsilon_n$, where $\varepsilon_n\to0$ along any
subsequence on which $q_{n+1}/q_n$ stays bounded, and $e_n\to\infty$ along any
subsequence on which $q_{n+1}/q_n\to\infty$. Moreover
\[
  e_n\ \ge\ 5D\ >\ 3\qquad\text{for every }n\ge3 .
\]
\end{proposition}

\begin{proof}
$V_1\ge H_1=2^{a_1}-3\ge13>1$, and $V_n$ increases, so $e_n$ is defined for $n\ge1$.
By Proposition~\ref{prop:sign}, $d_n-d_{n+1}\le|y-r_n|\le d_n$, and
$d_{n+1}/d_n\le2^{-2.6}$ by the proof of that proposition, so
$-\log_2|y-r_n|=-\log_2 d_n+w$ with $0\le w\le-\log_2(1-2^{-2.6})<0.27$. With
\eqref{eq:dsize} this gives
\begin{equation}\label{eq:ebook}
  -\log_2|y-r_n|=D\,(q_n+q_{n+1})+u,\qquad |u|\le\tfrac72+0.27<4,
\end{equation}
and by Lemma~\ref{lem:sizes} $\log_2 V_n=q_n+\eta_n$ with $|\eta_n|\le1$. Hence
$e_n=\bigl(D(1+R_n)q_n+u\bigr)/(q_n+\eta_n)$ with $R_n:=q_{n+1}/q_n\ge4$. If $R_n$ is
bounded this is $D(1+R_n)+O(1/q_n)$; if $R_n\to\infty$ then $e_n/\bigl(D(1+R_n)\bigr)\to1$
and both tend to $\infty$.

For the last claim, $e_n\ge5D$ is equivalent to $D(q_n+q_{n+1})+u\ge5D(q_n+\eta_n)$, that
is to
\[
  D\,(q_{n+1}-4q_n)\ \ge\ 5D\eta_n-u .
\]
The right-hand side is at most $5D+4<9$, since $D<1$. For the left-hand side,
$q_{n+1}-4q_n=(a_{n+1}-4)q_n+q_{n-1}\ge q_{n-1}$ by \eqref{eq:hyp}, so it is at least
$D\,q_{n-1}\ge\tfrac35 q_{n-1}$ by \eqref{eq:Dbig}. For $n\ge3$ we have
$q_{n-1}\ge q_2=a_2a_1+1\ge17$, hence the left-hand side is at least $10.2>9$. Finally
$5D>3$ by \eqref{eq:Dbig}.
\end{proof}

\begin{remark}\label{rem:qgrow}
The step $q_{n+1}-4q_n\ge q_{n-1}\to\infty$ is the only place where the \emph{growth} of
the convergent denominators is used, as opposed to the single inequality $q_{n+1}\ge4q_n$.
Without it one still gets the liminf form $\liminf_n\bigl(e_n-5D\bigr)\ge0$, which is
enough for Theorem~\ref{thm:parity} but not for a statement at a named index.
\end{remark}

\subsection{Every other reduced fraction}

A calculation along the endpoints alone gives only lower bounds. The next proposition is
what converts them into exact values. Note that the L\'opez--Stoll expansion is a
\emph{generalised} continued fraction: by \eqref{eq:LS2021} its adjacent determinant is
$3^{\,p_{n+1}+p_n-1}$, not $\pm1$, so the classical theory of best approximation does not
apply and the bound has to be proved by hand.

\begin{proposition}[cubic separation]\label{prop:cubic}
Assume \eqref{eq:hyp}. For every reduced fraction $A/B$ with $B\ge1$ that is not one of
the endpoints $r_n$,
\[
  \Bigl|\,y-\frac{A}{B}\,\Bigr|\;>\;\frac{1}{8192\,B^{3}} .
\]
\end{proposition}

\begin{proof}
Write $E_n=|y-r_n|\le d_n$. By \eqref{eq:Dbig} and $q_n\le q_{n+1}/4$,
\[
  D\,(q_n+q_{n+1})-q_n\;\ge\;\tfrac35(q_n+q_{n+1})-q_n
  \;\ge\;\tfrac35q_{n+1}-\tfrac25\cdot\tfrac{q_{n+1}}{4}\;=\;\tfrac12q_{n+1}.
\]
Combining with Lemma~\ref{lem:sizes} and \eqref{eq:dsize},
\[
  \log_2(V_nE_n)\le q_n+1-D(q_n+q_{n+1})+\tfrac72
   \le-\tfrac12q_{n+1}+\tfrac92
   \le-\tfrac12\log_2 V_{n+1}+\tfrac12+\tfrac92 ,
\]
the last step because $\log_2V_{n+1}\le q_{n+1}+1$. So $V_nE_n\le C\,V_{n+1}^{-1/2}$ with
$C:=2^{5}=32$. The denominators $V_n$ are
strictly increasing to $\infty$ and $V_0=1$, so for any $B\ge1$ there is a largest $n$
with $V_n<(2CB)^{2}$; then $V_{n+1}\ge(2CB)^{2}$ and therefore
\[
  E_n\le \frac{C}{V_n}V_{n+1}^{-1/2}\le\frac{C}{V_n\cdot 2CB}=\frac{1}{2BV_n}.
\]
Since $A/B\ne r_n=P'_n/V_n$ and both are reduced, $|AV_n-P'_nB|\ge1$, whence
$|A/B-r_n|\ge1/(BV_n)$ and
\[
  \Bigl|y-\frac{A}{B}\Bigr|\ \ge\ \frac{1}{BV_n}-E_n\ \ge\ \frac{1}{2BV_n}
  \ >\ \frac{1}{2B\cdot 4C^{2}B^{2}}\ =\ \frac{1}{8C^{2}B^{3}}\ =\ \frac{1}{8192\,B^{3}} .
\qedhere
\]
\end{proof}

\subsection{The parity formulas}

\begin{theorem}\label{thm:parity}
Let $x=[0;a_1,a_2,\dots]$ be irrational with $a_n\ge4$ for all $n$, let $p_n/q_n$ be its
convergents indexed from $p_0/q_0=0/1$, let $y=F^{*}(x)$ and $D=1-x\lb$. Then
\[
  \mu_-(y)=D\Bigl(1+\limsup_{n\ \mathrm{even}}\frac{q_{n+1}}{q_n}\Bigr),
  \qquad
  \mu_+(y)=D\Bigl(1+\limsup_{n\ \mathrm{odd}}\frac{q_{n+1}}{q_n}\Bigr),
\]
infinite values allowed. Both are at least $5D>3$.
\end{theorem}

\begin{proof}
Lower bounds. By Proposition~\ref{prop:sign} the endpoints of even index approach $y$
from below and those of odd index from above, so by Proposition~\ref{prop:en} each side
admits infinitely many approximations with exponent tending to $D(1+q_{n+1}/q_n)$ along
the corresponding parity class; take limits superior.

Upper bounds. Let $s>3$ and suppose $0<y-A/B<B^{-s}$ for infinitely many reduced $A/B$.
By Proposition~\ref{prop:cubic} all but finitely many of these are endpoints $r_n$, and by
Proposition~\ref{prop:sign} an endpoint below $y$ has even index. Hence
$s\le\limsup_{n\ \mathrm{even}}e_n$, which by Proposition~\ref{prop:en} equals
$D\bigl(1+\limsup_{n\ \mathrm{even}}q_{n+1}/q_n\bigr)$. Since that quantity is at least
$5D>3$, no value $s\le3$ can exceed it, and $\mu_-(y)$ is exactly as claimed. The
argument for $\mu_+$ is identical with ``odd'' in place of ``even''.
\end{proof}

\begin{corollary}\label{cor:periodic}
If $x=[0;\overline{a}]$ with an integer $a\ge4$, so that $\lambda:=1/x=(a+\sqrt{a^2+4})/2$,
then $\mu_-(y)=\mu_+(y)=\mu(y)=(1+\lambda)\bigl(1-\lb/\lambda\bigr)$. If
$x=[0;\overline{a,b}]$ with $a,b\ge4$ then
$\mu_-(y)=D(1+1/x)$ and $\mu_+(y)=D(1+b+x)$, so either direction can carry the larger
exponent.
\end{corollary}

\begin{proof}
For $[0;\overline a]$ every ratio $q_{n+1}/q_n$ tends to $\lambda$, and
$D=1-\lb/\lambda$. For $[0;\overline{a,b}]$ the even-index ratios tend to
$a+1/(b+x)=1/x$ and the odd-index ones to $b+x$.
\end{proof}

\subsection{Worked values}\label{ss:table}

All entries are produced by \code{scripts/verify\_exponents.py}; $e_n$ is the exponent of
the $n$th endpoint, computed from a certified enclosure of the actual error $|y-r_n|$ and
certified to the six decimals shown from both ends of that enclosure, and the last column
is the prediction of Proposition~\ref{prop:en}.

\begin{center}\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{llcccrrr}
\hline
slope $x$ & & $n$ & $q_n$ & side & $\log_2V_n$ & $e_n$ & $D(1+q_{n+1}/q_n)$\\
\hline
$[0;\overline{4}]=\sqrt5-2$ & $D=0.6258411080$ & 2 & 17 & below & 17.0 & 3.429583 & 3.276462\\
 & & 3 & 72 & above & 73.0 & 3.267442 & 3.276974\\
 & & 4 & 305 & below & 305.0 & 3.285423 & 3.276945\\
\hline
$[0;\overline{4,8}]=3\sqrt2-4$ & $D=0.6154236098$ & 2 & 33 & below & 33.0 & 3.230349 & 3.151715\\
 & & 3 & 136 & above & 137.0 & 5.665485 & 5.688143\\
 & & 4 & 1121 & below & 1121.0 & 3.154088 & 3.151781\\
\hline
$[0;\overline{8,4}]=(3\sqrt2-4)/2$ & $D=0.8077118049$ & 2 & 33 & below & 33.0 & 7.543677 & 7.465215\\
 & & 3 & 272 & above & 273.0 & 4.130866 & 4.136553\\
 & & 4 & 1121 & below & 1121.0 & 7.467696 & 7.465390\\
\hline
$[0;4,4,5,4,6,\dots]$ & $D=0.6260660703$ & 2 & 17 & below & 17.0 & 4.056684 & 3.903706\\
 & & 3 & 89 & above & 90.0 & 3.242489 & 3.249916\\
 & & 4 & 373 & below & 373.0 & 4.538777 & 4.531846\\
\hline
\end{tabular}
\end{center}

\noindent
The resulting exponents are
\begin{center}\small
\begin{tabular}{lll}
\hline
slope $x$ & $\mu_-\bigl(F^{*}(x)\bigr)$ & $\mu_+\bigl(F^{*}(x)\bigr)$\\
\hline
$[0;\overline{4}]=\sqrt5-2$ & $3.2769465848\ldots$ & $3.2769465848\ldots$\\
$[0;\overline{4,8}]=3\sqrt2-4$ & $3.1517814526\ldots$ & $5.6881392954\ldots$\\
$[0;\overline{8,4}]=(3\sqrt2-4)/2$ & $7.4653899913\ldots$ & $4.1365508981\ldots$\\
$[0;4,4,5,4,6,4,7,\dots]$ & $\infty$ & $5D=3.1303303514\ldots$\\
\hline
\end{tabular}
\end{center}

\noindent
The second and third rows are different slopes, and the larger exponent changes side
between them: for $[0;\overline{a,b}]$ the below-side wins exactly when $1/x>b+x$.

\subsection{Why \texorpdfstring{$a_n\ge4$}{a\_n >= 4}}\label{ss:threshold}

Hypothesis \eqref{eq:hyp} is used three times, and all three uses are governed by the
single inequality $D>3/5$: once to get $D(q_n+q_{n+1})-q_n\ge q_{n+1}/2$ in
Proposition~\ref{prop:cubic} (which also uses $q_{n+1}\ge4q_n$), once to get
$q_{n+2}-q_n\ge16q_n$ in Proposition~\ref{prop:sign}, and once to get $5D>3$, which is
what makes the endpoint exponents beat the cubic separation of
Proposition~\ref{prop:cubic}. With $a_1\ge4$ one has $x<1/4$ and so
$D>1-\tfrac14\lb=0.6037593748\ldots$, a margin of $0.0038$ over $3/5$. With $a_1=3$ the
slope can approach $1/3$, $D$ can fall to $0.4716791664\ldots$ and $5D$ to
$2.3583958321\ldots<3$: the endpoints no longer dominate and the method collapses.

\section{What each earlier source gives}\label{sec:credit}

\subsection{L\'opez--Stoll}
Everything in \S\ref{sec:onesided} is built on \cite[(15)--(22)]{LS09}: the corrected
endpoints \eqref{eq:rn}, the adjacent determinant and the alternating series
\eqref{eq:LS2021}, and the convergence $r_n\to y$. Lemma~\ref{lem:L11},
\eqref{eq:L14} and \eqref{eq:Fsrat} are also theirs. What \S\ref{sec:onesided} adds is
the reading of the signs (Proposition~\ref{prop:sign}), the exact reduced denominators
(Proposition~\ref{prop:red}), and the comparison against all other rationals
(Proposition~\ref{prop:cubic}).

\subsection{Borwein--Borwein, and the two normalisations}\label{ss:BB}

Borwein and Borwein \cite{BB93} study, for $0<\alpha<1$ and $\gamma\ge0$ with
$n\alpha+\gamma$ never integral,
\[
  G_{\alpha,\gamma}(z,w)=\sum_{n\ge1}z^{n}w^{\lfloor n\alpha+\gamma\rfloor},
  \qquad
  F_{\alpha,\gamma}(z,w)=\sum_{n\ge1}z^{n}\sum_{m=1}^{\lfloor n\alpha+\gamma\rfloor}w^{m},
\]
their (0.3) and (0.4) on p.~294, the latter being our $H$ of \eqref{eq:H}. Their
Theorem~0.1 assumes $|z|\le1$, $|w|\le1$, $|zw|\ne1$, $0<\alpha<1$, $\gamma\ge0$ and
$\alpha+\gamma<1$, and their duality relation (0.6), p.~295, reads
\begin{equation}\label{eq:BB06}
  F_{\alpha,\gamma}(z,w)=\frac{zw}{(1-z)(1-w)}-\frac{w}{1-w}\,G_{\alpha,\gamma}(z,w).
\end{equation}

Our left-hand point $(z,w)=(1/2,3)$ has $|w|>1$ and so lies outside that hypothesis.
One step of the Mahler chain repairs this. With $x$ as in Example~\ref{ex:main},
$a_1=\lfloor1/x\rfloor=4$, and $x'=1/x-4=[0;4,5,4,6,4,7,\dots]=0.2386164367\ldots$, the
functional equation of \cite[\S1]{BL23} gives
\[
  F_{x,0}\bigl(\tfrac12,3\bigr)
   =-F_{x',0}\bigl(\tfrac3{16},\tfrac12\bigr)+\tfrac3{13},
\]
and $zw/((1-z)(1-w))=3/13$, $w/(1-w)=1$ at $(z,w)=(3/16,1/2)$. Composing with
\eqref{eq:BB06} the rational terms cancel and
\begin{equation}\label{eq:BBid}
  6\,F^{*}(x)\;=\;F_{x,0}\bigl(\tfrac12,3\bigr)\;=\;G_{x',0}\bigl(\tfrac3{16},\tfrac12\bigr)
  \;=\;\sum_{n\ge1}\Bigl(\tfrac3{16}\Bigr)^{n}2^{-\lfloor nx'\rfloor}
  \;=\;0.2306265315937736\ldots
\end{equation}
At $(3/16,1/2)$ all of Theorem~0.1's hypotheses hold, so Borwein and Borwein already
expand this very number. Two consequences matter here, and they differ by a sign.

\begin{remark}[the normalisation decides the sides]\label{rem:sides}
The multiplier in \eqref{eq:BBid} is $+6$ with no additive constant, so
\[
  \mu_-\Bigl(G_{x',0}\bigl(\tfrac3{16},\tfrac12\bigr)\Bigr)=\mu_-\bigl(F^{*}(x)\bigr)=\infty,
  \qquad
  \mu_+\Bigl(G_{x',0}\bigl(\tfrac3{16},\tfrac12\bigr)\Bigr)=5D ;
\]
the $G$ normalisation \emph{preserves} the two sides. By contrast
$F_{x',0}(3/16,1/2)=3/13-6F^{*}(x)$ has multiplier $-1$, so it \emph{interchanges} them:
that number is Liouville from \emph{above} and has exponent $5D$ from \emph{below}. Any
transfer of a one-sided statement has to carry the sign of the multiplier; see
\code{scripts/verify\_reflection.py}, which checks the exchange on the endpoints
$3/13-6r_n$.
\end{remark}

\begin{remark}[Borwein--Borwein identify the infinite side]\label{rem:BB15}
Equation (1.5) of \cite[\S1, p.~299]{BB93} is a \emph{signed} expansion,
\[
  G_{\alpha,\gamma}(z,w)=G^{N}_{\alpha,\gamma}(z,w)
   +\frac{1-w}{w}\sum_{n\ge N}(-1)^{n+1}
    \frac{z^{t^{*}_n}w^{s^{*}_n}}{(1-z^{q_n}w^{p_n})(1-z^{q_{n+1}}w^{p_{n+1}})},
\]
and they observe immediately after it that \emph{at $\gamma=0$} one has
$t^{*}_N=q_N+q_{N+1}$ and $s^{*}_N=p_N+p_{N+1}$. For $0<z,w<1$ every factor is positive,
so the sign of the tail is $(-1)^{N+1}$: the approximants $G^{N}=A_N/B_N$ of their (0.9)
lie below $G$ for $N$ odd and above for $N$ even. Equivalently, and this is their own
computation on p.~298, $B_NG-A_N=z^{q_N}\sum_{n\ge1}z^{n}w^{p_N+\lfloor n\alpha\rfloor}
(w^{\Delta_n}-1)$ with $\Delta_n\in\{0,\operatorname{sign}\varepsilon_N\}$ and
$\varepsilon_N=q_N\alpha-p_N$, whose sign is $(-1)^{N}$. In Example~\ref{ex:main} the
large partial quotients of $x'$ sit at even index, that is at odd $N$, so the Liouville
approximants are the ones lying \emph{below}. Thus \eqref{eq:BBid} and
\cite[(1.5)]{BB93} together already identify the infinite side of our value in the $G$
normalisation. We verified $\operatorname{sign}(G-G^{N})=(-1)^{N+1}$ for $N\le6$ and, with
it, their Lemma~A2.1 in the form ``at most one $n\le q_{N+1}$ has $\Delta_n\ne0$'': in our
case exactly one does, at $n=q_{N+1}$, which is their $\gamma=0$ remark.
\end{remark}

What \cite{BB93} does \emph{not} give, as far as we can see, is the finite exponent on the
other side. Their quantitative work is \S5, which opens (p.~305) by setting
$G:=G_{\alpha,\gamma}(1/p,1/q)$ with $p,q$ positive integers, and their Theorem~0.4
(p.~297) carries the same hypothesis $z=1/p$, $w=1/q$, $pq>1$; our $z=3/16$ is not a
reciprocal integer. Their estimate (5.1), p.~305, is
$0<|G-h_N/k_N|=O\bigl(k_N^{-(1+q_{N+1}/q_N)(1/2+\epsilon)}\bigr)$, a \emph{lower} bound on
the approximation exponent carrying a factor $1/2$ from the case split on the same page;
the only statement about \emph{all} rationals invoked there is Roth's theorem (p.~306),
used contrapositively to exclude algebraicity, which says nothing once the value is known
transcendental. Their abstract (p.~293) asserts the Liouville conclusion ``for rational
$z,w\in[-1,1]$'', which would cover $(3/16,1/2)$; \S5 proves it at reciprocal integers,
and the extension is routine --- only the integrality of $k_N=p^{q_N}q^{p_N}B_N$ is at
stake, and for $z=u/v$, $w=s/t$ one takes $k_N=v^{q_N}t^{p_N}-u^{q_N}s^{p_N}$. We
therefore regard the \emph{Liouville} half of Example~\ref{ex:main} as substantially
contained in \cite{BB93}, and credit it accordingly.

\subsection{Mahler's method, and the exponent literature}

Transcendence of Hecke--Mahler values at algebraic points is Mahler \cite{Mahler29} for
quadratic slopes and Loxton--van der Poorten \cite[Theorem~8]{LvdP77} in general, with
Bugeaud--Laurent \cite[Theorem~1.1]{BL23} the sharpest current form. For \emph{exponents},
\cite[Theorem~1.3]{BL23} gives the regular continued fraction of an explicit rational
multiple of $F_{\theta,\rho}(1/b,\cdot)$ when $b\ge2$ and $a\equiv1\pmod{b-1}$ are
integers, and \cite[Theorem~1.5]{BL23} the irrationality exponent of
$\xi_{s_{\theta,\rho}}(1/b,1/a)$, again for integers $b\ge2$, $a\ge1$. Once a regular
continued fraction is known, the classical fact that even convergents lie below and odd
above yields both one-sided exponents at once; so for reciprocal-integer arguments the
parity phenomenon of Theorem~\ref{thm:parity} is not new, and we claim nothing there.
Our arguments $(1/2,3)$ and $(3/16,1/2)$ are not of that form. We note also, without
relying on it, that the exponent formula of \cite[Theorem~1.5]{BL23} involves only the
continued-fraction data of $\theta$ and $\rho$ and not the bases, so it is algebraic at a
quadratic slope, whereas the exponents of Corollary~\ref{cor:periodic} are affine in
$\lb$ with algebraic coefficients and nonzero slope, hence transcendental by
Gelfond--Schneider.

Nishioka, Shiokawa and Tamura \cite{NST92} study the same two-variable function with an
intercept and, according to the published description of that paper, obtain algebraic
independence at algebraic points when the partial quotients of $\theta$ are unbounded, and
irrationality measures at some rational points. We were unable to consult the original,
and state explicitly that we have verified from it nothing beyond its bibliographic data
and its classification (MSC 11J82, measures of irrationality and of transcendence): the
range of rational points covered by its measures is known to us only from a secondary
description, and we make no claim about it. An irrationality \emph{measure} is in any case
a two-sided statement, and no two-sided statement can produce a finite exponent for the
value of Example~\ref{ex:main}, whose two-sided exponent is infinite.

\subsection{The author's \texorpdfstring{$2$}{2}-adic work}

The parity-restricted limit superior used in Theorem~\ref{thm:parity}, the control of
reduced denominators by an adjacent determinant, and the comparison of a distinguished
family of approximants against all rationals all appear in \cite{DJ26hex} at the place
$2$: respectively its \S4, its Proposition~6.3 with Remark~6.6, and its Lemma~6.13, with
Corollary~6.15 for exactness under a region condition. Its \S4 also constructs a slope
whose partial quotients are bounded along one parity and unbounded along the other, which
is the device behind Example~\ref{ex:main}. The present note differs in one structural
respect that is not a matter of technique: $\Q_2$ carries no order, so no $2$-adic
argument can distinguish ``from above'' from ``from below''. Proposition~\ref{prop:sign},
which does, is the step that makes a sided statement possible.

\subsection{The two exponents at one slope}\label{ss:twoexp}

The combinatorics that governs $\mu_{\pm}(F^{*}(x))$ --- the continued fraction of $x$ ---
also governs the $2$-adic irrationality exponent of the conjugacy value of the same word.
The two numbers are different, and live in different completions of $\Q$; only their
exponents are being compared.

For the $2$-adic side we use \cite[Theorem~2.4]{DJ26v4}: for every irrational
$\gamma\in(0,\log_3 2]$,
\[
  \mu_2\bigl(\Phi(c_\gamma)\bigr)=1+\Lambda,\qquad
  \Lambda:=\limsup_k\frac{q_{k+1}}{q_k},
\]
both sides being $+\infty$ exactly when the partial quotients of $\gamma$ are unbounded,
and the same value being taken by $\Phi(1c_\gamma)$, $\Phi(0c_\gamma)$ and
$\Phi(\sigma^{m}c_\gamma)$. Here $c_\gamma$ is the characteristic Sturmian word of slope
$\gamma$ and intercept $0$; the word underlying $F^{*}$ is $m_x=1c_x$
\cite[Definition~10]{LS09}, which is covered by the last clause. That reference defines
$\mu_2(\xi)=\sup\{\mu:|\xi-r|_2\le H(r)^{-\mu}\text{ for infinitely many }r\in\Q\cap\Z_2\}$
with $H(p/q)=\max(|p|,q)$.

\begin{corollary}\label{cor:twoexp}
Let $x=[0;a_1,a_2,\dots]$ be irrational with every $a_n\ge4$. Then
\[
  \mu_{\R}\bigl(F^{*}(x)\bigr)=\bigl(1-x\lb\bigr)\cdot\mu_2\bigl(\Phi(c_x)\bigr),
\]
where $\mu_{\R}=\max(\mu_-,\mu_+)$ is the ordinary irrationality exponent; both sides are
$+\infty$ exactly when the partial quotients of $x$ are unbounded.
\end{corollary}

\begin{proof}
A limit superior over all indices is the larger of the limits superior over the even and
over the odd ones, so Theorem~\ref{thm:parity} gives
$\mu_{\R}(F^{*}(x))=\max(\mu_-,\mu_+)=D(1+\Lambda)$ with $D=1-x\lb$. Since $a_1\ge4$ forces
$x<1/4<\log_3 2$, \cite[Theorem~2.4]{DJ26v4} gives $\mu_2(\Phi(c_x))=1+\Lambda$. The two
height conventions agree in the limit: \cite{DJ26v4} normalises by $H(p/q)=\max(|p|,q)$ and
Definition~\ref{def:mu} by the denominator alone, and for rationals converging to a fixed
real number the two differ by a bounded factor, hence by $o(1)$ in the exponent.
\end{proof}

In plain terms: there is one sequence of good approximations to $F^{*}(x)$, indexed by $n$,
and the $n$th of them is worth the exponent $D(1+q_{n+1}/q_n)$. The parity of $n$ decides
which side of $F^{*}(x)$ that approximation falls on, so the two sides simply divide the one
sequence between them. The two-sided exponent sees only the best member of the whole
sequence, which is the larger of the two side-wise records; that is why taking the maximum
of $\mu_-$ and $\mu_+$ restores the full limit superior $\Lambda$, and with it the $2$-adic
value. The factor $D=1-x\lb$ is the only thing the real place contributes: it is the rate at
which the terms of the defining series of $F^{*}$ decay against the growth of the
denominators, and it has no $2$-adic counterpart, where every term is a unit times a power
of $2$ and no such discount occurs.

\emph{Credits.} The $2$-adic equality is \cite[Theorem~2.4]{DJ26v4}, which in turn rests on
the estimates of the author's earlier manuscript quoted there; the real equality is
Theorem~\ref{thm:parity} of the present note; the identification of the underlying word is
\cite[Definition~10 and Lemma~11]{LS09}. Nothing is deduced here that is not already in one
of the two theorems; what the corollary adds is that the same $\Lambda$ appears in both,
with the explicit conversion factor $D$.

\begin{remark}[the formula does not extend to all slopes]\label{rem:scope}
Take $x=\sqrt2-1=[0;\overline2]$, which lies in $(0,c)$ but has $a_n=2$. There
$\Lambda=1+\sqrt2$ and \cite[Theorem~2.4]{DJ26v4} still applies, giving
$\mu_2(\Phi(c_x))=2+\sqrt2=3.4142135624\ldots$, the left endpoint of the spectral gap
recorded there. But $D=1-(\sqrt2-1)\lb=0.3434870\ldots$ and
\[
  D\,(1+\Lambda)=1.1727384\ldots<2\le\mu_{\R}\bigl(F^{*}(x)\bigr),
\]
so the right-hand side of Corollary~\ref{cor:twoexp} is \emph{smaller} than any
irrationality exponent can be, and the identity fails. Nothing is wrong with either input:
the point is that at $a_n=2$ the endpoint family of \S\ref{sec:onesided} approximates worse
than the Dirichlet bound, so it no longer controls $\mu_{\R}$, and the real exponent is
decided by rationals this note says nothing about. The identity of
Corollary~\ref{cor:twoexp} holds exactly where the endpoints dominate, which under
\eqref{eq:hyp} is guaranteed by $5D>3$.
\end{remark}

\subsection{Priority}

We leave priority open. The transcendence of \S\ref{sec:identities} is a specialisation of
a 1977 theorem (1929 for quadratic slopes), and what is offered there is the substitution.
The Liouville half of Example~\ref{ex:main} is substantially \cite{BB93}, as is the
identification of the infinite side in the $G$ normalisation, by their (1.5). We have not
located the finite one-sided exponent, nor the parity formulas at a non-reciprocal
second argument, in the literature we could consult; we do not claim they are absent from
it.

\section{A question}\label{sec:question}

The hypothesis $a_n\ge4$ is sharp for the method of \S\ref{sec:onesided} and not,
as far as we know, for the conclusion.

\begin{question}\label{q:three}
What is $\mu\bigl(F^{*}([0;\overline3])\bigr)$, and are its two one-sided exponents equal?
\end{question}

\noindent
Here $x=(\sqrt{13}-3)/2=0.3027756377\ldots$, $\lambda=1/x=(3+\sqrt{13})/2$ and
$D=1-x\lb=0.5201119681\ldots$, which is below $3/5$. Since all ratios $q_{n+1}/q_n$
tend to $\lambda$, the endpoints still give the lower bound $\mu_{\pm}\ge D(1+\lambda)$
on both sides, numerically $2.2379251050\ldots$; and an argument of the shape of
Proposition~\ref{prop:cubic}, run with the next endpoint instead of the cubic bound,
gives $\mu\le1+\lambda/(D(1+\lambda)-1)=3.6679930992\ldots$.

Both inputs for the lower bound do survive at this slope.
Proposition~\ref{prop:signgen} assumes nothing about the partial quotients, and here
$n_0(x)=0$ because every $p_n/q_n\le\tfrac13<c$; and the estimate \eqref{eq:dsize} holds
with the same constant $\tfrac72$: from $p_n/q_n\le\tfrac13$ and $q_n\ge3$ we get
$3^{p_n}2^{-q_n}\le\bigl(3^{1/3}/2\bigr)^{q_n}\le\bigl(3^{1/3}/2\bigr)^{3}=\tfrac38$, with
equality at $n=1$, hence $\delta_n\le\log_2\tfrac85<0.68$ for $n\ge1$, while
$|E|\le\lb(\tfrac13+\tfrac1{10})<0.69$; the signed error of
\eqref{eq:dsize} therefore lies in $[-3.28,-0.21]$. What fails under $a=3$ is
Proposition~\ref{prop:cubic}, whose proof uses both $D\ge\tfrac35$ and
$q_{n+1}\ge4q_n$ --- which is why the upper bound just quoted has to be of a different
shape, and why it is quoted as a sketch.

The two bounds do not meet,
because $\lambda>(D(1+\lambda)-1)^{2}$; the first value of $\lambda$ at which they do meet
is $3.9778668799\ldots$. Now $\lambda([0;\overline3])=3.3027756377\ldots$ falls short of
that, while $\lambda([0;\overline4])=2+\sqrt5$ clears it. So $[0;\overline3]$
is the first slope of constant type at which the exact exponent --- let alone its two
one-sided refinements --- is left open by these arguments.

\appendix
\section{The same rational approximants at the real and \texorpdfstring{$3$}{3}-adic places}
\label{app:twoplaces}

Keep the hypotheses and notation of \S\ref{sec:onesided}. Thus $x=[0;a_1,a_2,\dots]$ with
$a_i\ge4$, its convergents are $p_n/q_n$, and $r_n=P'_n/V_n$ are the corrected, reduced
endpoints of \eqref{eq:rn}. The series for $y_\infty:=F^{*}(x)$ of
Lemma~\ref{lem:seriesFs} also converges in $\Z_3$, because $2$ is a unit there. Denote
that second sum by
\begin{equation}\label{eq:y3}
  y_3:=\sum_{j\ge1}3^{\,j-1}2^{-\lceil j/x\rceil}\quad\text{in }\Z_3,
  \qquad|3|_3=1/3 ;
\end{equation}
each term has $3$-adic valuation exactly $j-1$. It is a different number from
$y_\infty$, in a different completion of $\Q$; the two are values of one formal series at
two places. The determinant of L\'opez and Stoll --- their (20), reproduced in
\eqref{eq:LS2021} --- determines how closely one and the same rational endpoint
approximates the two sums.

\begin{proposition}\label{prop:twoplaces}
Put $M_n:=p_n+p_{n+1}-1$. For every $n\ge0$,
\begin{equation}\label{eq:v3r}
  v_3\bigl(y_3-r_n\bigr)=M_n ,
\end{equation}
and for consecutive endpoints one has the exact identity
\begin{equation}\label{eq:exactprod}
  V_nV_{n+1}\,\bigl|r_{n+1}-r_n\bigr|\,\bigl|r_{n+1}-r_n\bigr|_3=1 ,
\end{equation}
while at the two limits
\begin{equation}\label{eq:limprod}
  \lim_{n\to\infty}V_nV_{n+1}\,\bigl|y_\infty-r_n\bigr|\,\bigl|y_3-r_n\bigr|_3=1 .
\end{equation}
\end{proposition}

\begin{proof}
By \eqref{eq:LS2021}, $r_{n+1}-r_n=(-1)^{n}3^{M_n}/(V_nV_{n+1})$, and $3\nmid V_n$ by
Proposition~\ref{prop:red}; so $r_n\in\Z_3$, $|r_{n+1}-r_n|_3=3^{-M_n}$, and
\eqref{eq:exactprod} is immediate on multiplying the three factors. The valuations $M_n$
increase strictly to infinity, since $M_{n+1}-M_n=p_{n+2}-p_n=a_{n+2}p_{n+1}>0$. The
endpoints therefore have a $3$-adic limit, and in an ultrametric series with strictly
increasing valuations the first increment in the tail determines the valuation of the
error exactly, which gives \eqref{eq:v3r} for that limit.

To identify the limit, fix $J\ge1$ and take $n$ even with $p_n\ge J$. Formula
\eqref{eq:Fsrat} writes $r_n$ --- which for even $n$ is the bare value
$F^{*}(p_n/q_n)$ --- as
\[
  \frac{\sum_{j=1}^{p_n}3^{\,j-1}2^{-\lceil jq_n/p_n\rceil}}{1-3^{p_n}2^{-q_n}} ,
\]
an identity between rational numbers and hence valid in $\Q_3$. Its denominator is $1$
modulo $3^{J}$, since $p_n\ge J$. For each fixed $j\ge1$ the number $j/x$ is irrational,
so $\lceil jq_n/p_n\rceil=\lceil j/x\rceil$ for all large $n$, as in the proof of
Lemma~\ref{lem:seriesFs}; choose $n$ beyond the finitely many exceptions for
$1\le j\le J$. The terms with $j>J$ of either sum vanish modulo $3^{J}$. Hence
$r_n\equiv y_3\pmod{3^{J}}$ for all large even $n$, and the $3$-adic limit of the
endpoints is $y_3$.

At the real place put $d_n=|r_{n+1}-r_n|$, which is the $d_n$ of \eqref{eq:rn}. By
\eqref{eq:v3r} and \eqref{eq:exactprod}, $V_nV_{n+1}d_n|y_3-r_n|_3=1$ exactly;
Proposition~\ref{prop:sign} bounds $|y_\infty-r_n|/d_n$ between $1-d_{n+1}/d_n$ and $1$;
and by \eqref{eq:dsize}, $\log_2(d_{n+1}/d_n)=-D(q_{n+2}-q_n)+O(1)$ with
$D=1-x\lb>0$, so $d_{n+1}/d_n\to0$. This proves \eqref{eq:limprod}.
\end{proof}

\begin{remark}\label{rem:split}
In logarithmic form \eqref{eq:limprod} says that the two exponents of one endpoint add
up: with $e_n$ as in Proposition~\ref{prop:en} and
$f_n:=-\log|y_3-r_n|_3/\log V_n=M_n\log3/\log V_n$,
\[
  e_n+f_n=1+\frac{\log_2V_{n+1}}{\log_2V_n}+o(1)
         =1+\frac{q_{n+1}}{q_n}+o\Bigl(1+\frac{q_{n+1}}{q_n}\Bigr),
\]
the real place taking the proportion $D$ of that sum and the place above $3$ the
proportion $1-D=x\lb$, by Proposition~\ref{prop:en} and $M_n=x(q_n+q_{n+1})+O(1)$. Since
$|\cdot|_3$ has no sides there is no parity split at $3$, and for the same reason
\eqref{eq:v3r} yields only the lower bound $\mu_3(y_3)\ge(1-D)(1+\Lambda)$,
$\Lambda:=\limsup_nq_{n+1}/q_n$, for the $3$-adic irrationality exponent: an equality
would need an analogue of Proposition~\ref{prop:cubic} at the prime $3$, which we do not
prove. One quantity $\Lambda$ nevertheless governs three places at once, by
Theorem~\ref{thm:parity} and Corollary~\ref{cor:twoexp}:
$\mu_{\R}(F^{*}(x))=D(1+\Lambda)$, $\mu_3(y_3)\ge(1-D)(1+\Lambda)$ and
$\mu_2(\Phi(c_x))=1+\Lambda$.
\end{remark}

\begin{corollary}\label{cor:twoplaces}
Let $x=[0;4,4,5,4,6,4,7,4,\dots]$ be the slope of Example~\ref{ex:main}. Then for every
$M>0$ and all sufficiently large even $n$,
\[
  0<y_\infty-r_n<V_n^{-M},\qquad 0<\bigl|y_3-r_n\bigr|_3<V_n^{-M} .
\]
In particular $y_3$ is a $3$-adic Liouville number and is transcendental over $\Q$.
\end{corollary}

\begin{proof}
Along even $n$ one has $q_{n+1}/q_n\to\infty$ (Example~\ref{ex:main}), so
Proposition~\ref{prop:en} and the sign of Proposition~\ref{prop:sign} give the real
inequality, with $y_\infty-r_n>0$ because $n$ is even. For the $3$-adic one,
$-\log_2|y_3-r_n|_3=M_n\lb$ with $M_n=x(q_n+q_{n+1})+O(1)$, while
$\log_2V_n=q_n+O(1)$ by Lemma~\ref{lem:sizes}; hence
$-\log|y_3-r_n|_3/\log V_n=x\lb\,(1+q_{n+1}/q_n)+o(1+q_{n+1}/q_n)\to\infty$. The ordinary
rational height $\max(|P'_n|,V_n)$ is comparable to $V_n$, since $(r_n)$ is bounded in
$\R$.

Suppose a nonzero $f\in\Z[X]$ of degree $d$ vanished at $y_3$. Since $r_n\to y_3$ in
$\Z_3$ and $f$ has finitely many roots, the integers $N_n:=V_n^{d}f(r_n)$ are eventually
nonzero, and $|N_n|\ll_f V_n^{d}$ by the previous sentence. As $f$ has integer
coefficients it is $1$-Lipschitz on $\Z_3$, so
$|N_n|_3=|f(r_n)|_3=|f(r_n)-f(y_3)|_3\le|y_3-r_n|_3$. Taking $M>d$ above therefore gives
$|N_n|\,|N_n|_3<V_n^{d}\cdot V_n^{-M}\cdot O(1)<1$ for $n$ large, contradicting
$|N_n|\,|N_n|_3\ge1$ for a nonzero integer.
\end{proof}

\begin{example}[the smallest row, by hand]\label{ex:hand}
In Example~\ref{ex:main} one has $a_1=a_2=4$, so $p_1/q_1=1/4$ and $H_1=2^{4}-3=13$,
giving
\[
  r_1=d_0=\frac{3^{\,p_0+p_1-1}}{2H_0H_1}=\frac1{26},\qquad M_1=p_1+p_2-1=1+4-1=4 .
\]
So \eqref{eq:v3r} says that $1/26$ agrees with $y_3$ modulo $3^{4}=81$ --- both are $53$
there --- and differs from it modulo $3^{5}=243$. Since $M_1=a_2$, the length of the
agreement at this first row is read off the second partial quotient alone.
\end{example}

\begin{remark}[scope]\label{rem:threescope}
Corollary~\ref{cor:twoplaces} is a Liouville-type argument and needs
$q_{n+1}/q_n\to\infty$, hence unbounded partial quotients. For $x$ of bounded type it
gives only the finite lower bound of Remark~\ref{rem:split}, and the transcendence of
$y_3$ is left open here --- the reverse of the situation in $\R$, where
Corollary~\ref{cor:transc} gives transcendence of $F^{*}(x)$ at \emph{every} irrational
$x\in(0,c)$; no $p$-adic analogue of that input is invoked above. Nothing in this appendix
bears on Question~\ref{q:three}, which concerns a slope of bounded type, nor on the value
$\mu_+(F^{*}(x))=5D$ of Example~\ref{ex:main}, which is a statement at the real place
alone.
\end{remark}

\noindent
\emph{Credits.} The determinant and the alternating expansion \eqref{eq:LS2021} are
\cite[(20),(21)]{LS09}, and the rational identity \eqref{eq:Fsrat} rests on their
\eqref{eq:L14}; everything above is those identities read at the prime $3$, so the result
is stated as a corollary of \S\ref{sec:identities}--\S\ref{sec:onesided} and we leave
priority open. The question of what the expansion does at a non-archimedean place was
suggested by the simultaneous-approximation bounds of \cite{OAItensor}, which limit how
accurately an algebraic tensor can be approximated at an archimedean place and at places
above a fixed prime at once; nothing from \cite{OAItensor} is used here.

\section*{Verification}

The numerical assertions above are reproduced by four standard-library Python~3 scripts,
all four of which accompany this version.
Every comparison that decides something is an exact integer or rational comparison;
\code{Decimal} is used only to print, and wherever an irrational quantity has to be
compared the scripts use a certified rational bracket and assert that the bracket decides
the comparison. In particular the error $|y-r_n|$ of each endpoint is enclosed
\emph{independently} of the identity \eqref{eq:LS2021} --- from the defining series of
$F^{*}$ alone, with the precision raised adaptively --- and the enclosure is then tested
for containment in $[d_n-d_{n+1},d_n]$; each exponent printed in \S\ref{ss:table} is
certified to its six displayed decimals from \emph{both} ends of that enclosure. Containment
at the deepest rows of the two alternating slopes needs a bracket narrower than $d_{n+2}$,
which costs tens of thousands of series terms; those rows are reported as
\textsc{inconclusive} by default and close under \code{--deep}. An inconclusive bracket is
never counted as a pass.

\begin{center}\small
\begin{tabular}{lll}
\hline
script & covers & checks (default)\\
\hline
\code{verify\_identities.py} & \S\ref{sec:identities}: Theorems~\ref{thm:A}--\ref{thm:B}, hypotheses & 42\,559\\
\code{verify\_exponents.py} & \S\ref{sec:onesided}: endpoints, signs, exponents, tables & 329\\
\code{verify\_reflection.py} & \S\ref{ss:BB}: \eqref{eq:BBid}, the sides, \cite[(1.5)]{BB93} & 87\,972\\
\code{verify\_two\_places.py} & Lemma~\ref{lem:sizes}, \S\ref{sec:question}, Appendix~\ref{app:twoplaces} & 354\\
\hline
\end{tabular}
\end{center}

The fourth script tests Appendix~\ref{app:twoplaces} without using any of it: it
recomputes $y_3$ modulo $3^{700}$ from the ceiling series \eqref{eq:y3} with every ceiling
certified by the rational bracket for $x$, recomputes the endpoints from their own
formulas \eqref{eq:rn}, and compares the two; it checks \eqref{eq:v3r} at both parities of
$n$, the exact identity \eqref{eq:exactprod}, and \eqref{eq:limprod} with
$|F^{*}(x)-r_n|$ enclosed from the defining series alone. It also rebuilds the enclosure
\eqref{eq:dsize} as an exact rational interval out of the ranges used in the proof of
Lemma~\ref{lem:sizes}, for $n=0$ as well as $n\ge1$, and does the same at
$x=[0;\overline3]$, confirming that \eqref{eq:dsize} holds there with the same constant
$\tfrac72$, as \S\ref{sec:question} asserts.

\noindent
Run them with \code{sh scripts/run\_all.sh}, which invokes all four. The counts in the
table are the default runs: $42\,559$, $329$, $87\,972$ and $354$ checks, with two
inconclusive containments in the second script and seven in the fourth. The second and
fourth accept \code{--deep}, which raises the precision ceiling until every containment
closes: \code{331/331} and \code{361/361} checks, no inconclusive brackets. The first and
third have no \code{--deep} mode and are unchanged by it.

\noindent
The four scripts, \code{lsmath.py} and \code{run\_all.sh} that accompany \emph{this
version} are the ones these counts refer to; the copy in the repository below may lag
behind it, and in particular an earlier \code{run\_all.sh} there invokes only the first
three. Source, this PDF and the scripts are at
\begin{center}\small
\href{https://github.com/innerlightr-wq/collatz-two-block-occupation/tree/main/notes/lopez-stoll-staircases}{\texttt{github.com/innerlightr-wq/collatz-two-block-occupation}}\\
\href{https://github.com/innerlightr-wq/collatz-two-block-occupation/tree/main/notes/lopez-stoll-staircases}{\texttt{/tree/main/notes/lopez-stoll-staircases}}
\end{center}

\end{document}